\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\title[Regular quotients of one-cycles on a fourfold]
{Unbounded regular quotients of one-cycles\\ on a fourfold}
\author{Wenchuan Hu}
\date{\today}

\address[Wenchuan Hu]{School of Mathematics, Sichuan University,
Chengdu 610064, P. R. China}
\email{wenchuan@scu.edu.cn, huwenchuan@gmail.com}
\author{Peihan Wu}
\address[Peihan Wu]{School of Mathematics, Sichuan University,
Chengdu 610064, P. R. China}
\email{3119567113@qq.com}

\begin{document}
\begin{abstract}
We construct a smooth projective complex fourfold \(X\) for which the
group of algebraically trivial one-cycles has no algebraic representative.
We take \(X\) to be the product of a plane quartic \(D\) and three
elliptic curves. For every positive integer \(r\) we construct a
surjective regular homomorphism to \(J(D)^r\) with a section on points
given by exterior products in the kernel of the Walker map. On the
product of the elliptic curves a projected Abel--Jacobi image is free
abelian of countably infinite rank. We extend its integral characters
to regular homomorphisms by varying the quartic and computing degrees
on the two rulings of exceptional quadrics. The exterior products
also give a free direct summand of countably infinite rank in the
kernel of the Lawson cycle map \(L_1H_3(X)\rightarrow H_3(X,\mathbb{Z})\).
Its image in the fundamental group of the Hausdorff quotient of the
algebraically trivial Chow group is again a direct summand of the same
rank. The fourfold answers two questions of Chen and Hu in the negative.
Walker density fails, and the ranks of the corresponding fundamental
groups for one-cycles and two-cycles are different.
\end{abstract}
\maketitle

\section{Introduction}

Let \(X\) be a smooth projective variety over an algebraically closed
field \(k\).
Write \(A^p(X)=\operatorname{CH}^p(X)_{\mathrm{alg}}\) for the subgroup of
algebraically trivial classes in the Chow group of codimension \(p\) with
integral coefficients. A homomorphism \(\varphi\colon A^p(X)\rightarrow B(k)\) with
\(B\) an abelian variety over \(k\) is \emph{regular} if, for every
smooth connected \(k\)-variety \(T\), point \(t_0\in T(k)\) and class
\(Z\in\operatorname{CH}^p(T\times X)\), the map
\[
 t\longmapsto \varphi(Z_t-Z_{t_0})
\]
is induced by a morphism \(T\rightarrow B\). Here \(Z_t\) is the refined pullback
to the fibre at \(t\). An \emph{algebraic representative} is a surjective
regular homomorphism through which every regular homomorphism factors
uniquely by a homomorphism of abelian varieties.

The existence problem goes back to Samuel's 1958 Edinburgh address
\cite[Section~2.5, Remark~(2), p.~478]{Samuel}. He asked for a universal
rational homomorphism on the group of all cycles of a fixed codimension.
In his 1970 Nice address, Kleiman \cite[pp.~445--446]{Kleiman} formulated
the problem for algebraically trivial cycles, with regularity expressed in
terms of families. Saito \cite[Example~1.3.1 and Theorem~2.2(ii)]{Saito}
identified the obstruction to existence as the absence of a uniform bound
on the dimensions of surjective regular quotients. See also
\cite[Section~1.4 and Proposition~5.3]{ACVregular} for the functorial formulation.
Divisors and zero-cycles have algebraic representatives given by the reduced
Picard variety and the Albanese variety. In codimension two existence is
due to Murre \cite[Theorem~A]{Murre}, with the correction of Kahn
\cite{Kahn}. We prove that the bound fails already for one-cycles on a
fourfold, the first case left open by these results.

For a smooth connected projective curve \(D\), write
\(J(D)=\operatorname{Pic}^0(D)\). For a variety over a subfield of
\(\mathbb{C}\), homological triviality means the vanishing of the integral
cycle class after extension to \(\mathbb{C}\).

\begin{theorem}\label{theorem:main}
There exist a countable algebraically closed subfield \(k\subset\mathbb{C}\),
a smooth plane quartic \(D/k\) and elliptic curves \(E_1,E_2,E_3\) over \(k\)
with the following property. Write \(Y=E_1\times E_2\times E_3\) and
\(X=D\times Y\). There are homologically trivial classes
\(z_j\in\operatorname{CH}^2(Y)\) and regular homomorphisms
\(\varphi_i\colon A^3(X)\rightarrow J(D)(k)\), for \(i,j\geq 1\), such that
\begin{equation}\label{equation:splitting}
 \varphi_i(\xi\times z_j)=\delta_{ij}\xi
 \qquad\text{for every }\xi\in J(D)(k).
\end{equation}
After extension of scalars the regular homomorphisms
\(\varphi_{i,\mathbb{C}}\colon A^3(X_{\mathbb{C}})\rightarrow
J(D_{\mathbb{C}})(\mathbb{C})\) satisfy \eqref{equation:splitting}
with \(z_j\) replaced by \((z_j)_{\mathbb{C}}\) for every
\(\xi\in J(D_{\mathbb{C}})(\mathbb{C})\).
\end{theorem}

Here \(\delta_{ij}\) is the Kronecker delta. We usually suppress the
subscript \(\mathbb{C}\) on a base-changed homomorphism. By adjunction
\(D\) has genus three. For every \(r\geq 1\) the
first \(r\) homomorphisms give a regular quotient of dimension \(3r\)
with section on points
\[
 (\xi_1,\ldots,\xi_r)\longmapsto \sum_{j=1}^r \xi_j\times z_j.
\]
In particular, the dimensions are unbounded on a single fourfold.

For this fourfold let \(\psi\colon A^3(X_{\mathbb{C}})\rightarrow J_a^3(X_{\mathbb{C}})\)
be the classical Abel--Jacobi map onto its image, and let
\(\widetilde{\psi}\colon A^3(X_{\mathbb{C}})\rightarrow J_W^3(X_{\mathbb{C}})\)
be the Walker map, with \(J_W^3\) the Jacobian of the integral coniveau
substructure \(N^2H^5(X_{\mathbb{C}},\mathbb{Z}(3))\) modulo torsion.
Here coniveau at least two means support in codimension at least two.
Both maps are regular and \(\psi=\alpha\circ\widetilde{\psi}\) for an
isogeny \(\alpha\colon J_W^3(X_{\mathbb{C}})\rightarrow J_a^3(X_{\mathbb{C}})\)
\cite[Corollary~5.9]{Walker}, \cite[Theorem~1.1, Corollary~2.6 and Remark~2.7]{Suzuki}. Following Kleiman
\cite[p.~446]{Kleiman}, let \(A^3_{\mathrm{ab}}(X_{\mathbb{C}})\)
be the intersection of the kernels of all regular homomorphisms on
\(A^3(X_{\mathbb{C}})\).

\begin{corollary}\label{corollary:obstruction}
Neither \(A^3(X)\) nor \(A^3(X_{\mathbb{C}})\) admits an algebraic
representative. For every \(r\geq 1\) the section above takes complex
points into \(\ker\widetilde{\psi}\subseteq\ker\psi\). The exterior
products identify \(\bigoplus_{j\geq1}J(D)(\mathbb{C})\) with a direct
summand of each of the abelian groups
\[
 \ker\widetilde{\psi}/A^3_{\mathrm{ab}}(X_{\mathbb{C}})
 \quad\text{and}\quad
 \ker\psi/A^3_{\mathrm{ab}}(X_{\mathbb{C}}).
\]
\end{corollary}

\begin{proof}
The first assertion follows from Saito's criterion. The correspondence
\(\Delta_D\times z_j\), where \(\Delta_D\) is the diagonal of \(D\),
acts trivially from \(H^1(D,\mathbb{Z})\) to \(H^5(X,\mathbb{Z})\)
because the class of \(z_j\) vanishes. Functoriality of Abel--Jacobi
maps for correspondences \cite[p.~813, after (3.1)]{Vial} therefore
gives \(\psi(\xi\times z_j)=0\). The Walker image of this subgroup is
contained in the finite kernel of the comparison isogeny and is divisible,
hence zero. By \eqref{equation:splitting} the exterior products
are jointly injective on the direct sum even after passage to the
quotient by \(A^3_{\mathrm{ab}}(X_{\mathbb{C}})\). Their image is
divisible, hence injective as an abelian group \cite[Tag~01D7]{Stacks}.
This proves both splittings.
\end{proof}

Corollary~\ref{corollary:obstruction} answers both questions in \cite[Section~3, Questions~3.1 and~3.2]{Suzuki}
in the negative. For the modern formulation of the existence question Suzuki
refers to Murre's Torino lectures \cite[p.~132]{MurreLectures}. The distinction between the two questions
and universality of the classical Abel--Jacobi map is essential.
On the fourfold of Ottem and Suzuki
\cite[Corollary~4.2 and Remark~4.3]{OttemSuzuki} the comparison isogeny
has nonzero kernel and the Walker map is universal. In our example
the natural surjection from \(A^3(X_{\mathbb{C}})/A^3_{\mathrm{ab}}(X_{\mathbb{C}})\)
to \(A^3(X_{\mathbb{C}})/\ker\psi\) has non-torsion kernel.
In particular its kernel is infinite, contrary to the isogeny expectation
recorded in
\cite[arXiv version, p.~2]{HernandezPelaez}.

The same classes distinguish Picard and abelian equivalence in the
sense of \cite[p.~446]{Kleiman}. Every correspondence to divisors kills
\(\xi\times z_j\) by Abel--Jacobi functoriality and injectivity for
divisors. If \(\xi\) has infinite order, no nonzero multiple of
\(\xi\times z_j\) is abelian equivalent to zero, by
\eqref{equation:splitting}. Kahn \cite[discussion preceding Conjecture~1]{Kahn}
already pointed out examples with infinite \(\ell\)-torsion in
codimension three. Here the classes are detected by regular quotients
of unbounded dimension. The specific product of
a generic abelian threefold and a nonisotrivial elliptic curve in
\cite[Conjecture~1]{Kahn} remains outside the scope of the argument.

\subsection*{Integral characters}
The proof consists of two results which we state separately.
For a product \(Y\) of three elliptic curves over a subfield of
\(\mathbb{C}\), let \(\iota_i\) denote inversion on the \(i\)-th factor.
Set
\[
 P=\prod_{i=1}^3(1-\iota_i^*),\qquad
 V=\bigotimes_{i=1}^3 H^1(E_i,\mathbb{Z})\subset H^3(Y,\mathbb{Z}).
\]
We use singular cohomology of the complex points. For an abelian group
\(M\) write \(M_{\mathbb{Q}}=M\otimes_{\mathbb{Z}}\mathbb{Q}\) and similarly
for \(\mathbb{C}\). Let \(\pi\) be the integral K\"unneth projection
onto \(V\). On \(H^3\) the operator \(P\) is \(8\pi\) followed by inclusion,
and on all other degrees it vanishes. With \(F^\bullet\) the Hodge
filtration, define
\[
 \nu(z)=\pi\operatorname{AJ}_Y(Pz)\in
 J(V)=V_{\mathbb{C}}/(F^2V_{\mathbb{C}}+V),\qquad
 z\in\operatorname{CH}^2(Y_{\mathbb{C}}).
\]
Here \(\operatorname{AJ}_Y\) is the ordinary Abel--Jacobi map on
homologically trivial cycles. Thus projection is taken after applying
this map. Write \(\Gamma_Y=\operatorname{im}\nu\).

\begin{theorem}\label{theorem:characters}
There exist a countable algebraically closed field \(F\subset\mathbb{C}\)
and a product \(Y/F\) of three elliptic curves such that \(V_{\mathbb{Q}}\)
is a simple Hodge structure and \(\Gamma_Y\) is free abelian of
countably infinite rank. The map \(\nu\) kills algebraic equivalence,
and a basis of \(\Gamma_Y\) lifts to homologically
trivial cycles over \(F\). In particular the Griffiths group
\[
 \operatorname{Griff}^2(Y_{\mathbb{C}})=
 \operatorname{CH}^2(Y_{\mathbb{C}})_{\mathrm{hom}}/A^2(Y_{\mathbb{C}})
\]
has a free abelian direct summand of countably infinite rank.
\end{theorem}

Only values attained by cycles enter this statement. The group of all
points of \(J(V)\) is divisible. Even infinite rank modulo every prime
would not by itself produce an integral character, as the direct sum of
countably many copies of \(\mathbb{Z}[1/2]\oplus\mathbb{Z}[1/3]\) illustrates.

\subsection*{Extension to regular homomorphisms}
Let \(F\subset\mathbb{C}\) be countable and algebraically closed.
Take a point \(d\) of the parameter space \(\mathbb{P}^{14}\) of plane
quartics that is generic over \(F\). Thus it lies on no proper closed
subset defined over \(F\). Let \(k\) be the algebraic closure of \(F(d)\)
in \(\mathbb{C}\) and \(D/k\) the corresponding smooth plane quartic.

\begin{theorem}\label{theorem:extension}
Let \(F\subset\mathbb{C}\) be countable and algebraically closed, and let
\(Y/F\) be a product as above with \(V_{\mathbb{Q}}\) simple. With \(D\)
and \(k\) as just defined, one can assign to each homomorphism
\(\chi\colon\Gamma_Y\rightarrow\mathbb{Z}\) a regular homomorphism
\(\varphi_\chi\colon A^3(D\times Y_k)\rightarrow J(D)(k)\) satisfying
\[
 \varphi_\chi(\xi\times z)=\chi(\nu(z_{\mathbb{C}}))\,\xi
 \quad\text{for }\xi\in J(D)(k),\quad z\in\operatorname{CH}^2(Y_k).
\]
The assignment \(\chi\mapsto\varphi_\chi\) is additive.
\end{theorem}

\subsection*{Lawson homology and the Walker map}
In this subsection we work over \(\mathbb{C}\). We retain the notation
\(X,Y,D,z_j,\varphi_i\) for the base changes of the varieties, cycle
classes and regular homomorphisms constructed in the proof of
Theorem~\ref{theorem:main}. For a smooth projective complex variety
\(M\), let \(Z_p(M)\) be the topological
group of algebraic cycles of dimension \(p\) with the Chow topology.
Write \(G_p(M)\) for its identity component and \(R_p(M)\) for the
subgroup of cycles rationally equivalent to zero. Thus \(G_p(M)\)
consists of the algebraically trivial cycles \cite[Lemma~2.1]{Hu}.
Let
\[
 Q_p(M)=G_p(M)/\overline{R_p(M)},\qquad
 \Lambda_p(M)=\pi_1(Q_p(M),0),\qquad
 s_p(M)=\operatorname{rank}_{\mathbb{Z}}\Lambda_p(M).
\]
The bar denotes closure in the Chow topology. Let
\(L_pH_{2p+m}(M)=\pi_m(Z_p(M),0)\) for \(m\geq 0\), and write
\(\Phi_{p,2p+m}\) for the Lawson cycle map to \(H_{2p+m}(M,\mathbb{Z})\).
A subscript \(\mathrm{hom}\) denotes its kernel. The quotient by
\(\overline{R_1(X)}\) induces
\(\kappa_1\colon L_1H_3(X)=\pi_1(G_1(X),0)\rightarrow\Lambda_1(X)\).

The classes \(z_j\) in Theorem~\ref{theorem:main} are the lifts of a
basis in Theorem~\ref{theorem:characters}. Their classes modulo algebraic
equivalence belong to \(L_1H_2(Y)_{\mathrm{hom}}=\operatorname{Griff}^2(Y)\).
We use the identification \(L_0H_1(D)=H_1(D,\mathbb{Z})\)
\cite[p.~914, (2.4) and Proposition~2.5]{Walker}.

\begin{theorem}\label{theorem:lawson}
Let \(H=H_1(D,\mathbb{Z})\). Exterior product with the classes of
\(z_j\) induces a split injection
\[
 U\colon\bigoplus_{j\geq 1}H\longrightarrow L_1H_3(X)_{\mathrm{hom}},
 \qquad (a_j)_{j\geq 1}\longmapsto\sum_j a_j\times z_j .
\]
There is a homomorphism
\(r\colon\Lambda_1(X)\rightarrow\bigoplus_{j\geq 1}H\)
such that \(r\kappa_1 U\) is the identity.
\end{theorem}

Let \(\beta_W\colon G_1(X)\rightarrow J_W^3(X)(\mathbb{C})\) be the
composition of the map to Chow classes with \(\widetilde{\psi}\).
It descends continuously to \(Q_1(X)\) by \cite[Lemma~6.1]{Hu}.
Denote the induced homomorphism on fundamental groups by
\(\rho_W\colon\Lambda_1(X)\rightarrow H_1(J_W^3(X),\mathbb{Z})\).
Following \cite[Theorem~8.2]{Hu}, we denote \(\ker\rho_W\) by
\(K_1^{\mathrm{per}}(X)\).
Walker density for one-cycles means that \(R_1(X)\) is dense in
\(\ker\beta_W\) \cite[Section~6.1]{ChenHu}.

\begin{corollary}\label{corollary:density}
The image of \(\kappa_1 U\) is a direct summand of
\(K_1^{\mathrm{per}}(X)\), which is free abelian of countably infinite
rank. In particular,
\[
 \overline{R_1(X)}\subsetneq\ker\beta_W,\qquad
 s_1(X)=\aleph_0,\qquad s_2(X)=2\dim J_a^2(X)<\infty .
\]
\end{corollary}

Here \(J_a^2(X)\) is the image of the Abel--Jacobi map on \(A^2(X)\).
We index Jacobians by codimension throughout, so this is the Jacobian
denoted by \(J_a^3(X)\) in \cite{ChenHu}, where the superscript is the
cohomological degree. Corollary~\ref{corollary:density} answers the
first two questions of \cite[Section~8.5]{ChenHu} in the negative. Walker
density can fail, and the equality \(s_p(X)=s_{\dim X-p-1}(X)\)
need not hold without additional hypotheses.

Hu \cite{HuAJ} studied infinite rational rank in the kernel of the
Lawson cycle map for other fourfolds. For the product of an elliptic
curve and a suitable quintic threefold see
\cite[Theorem~1.3 and Section~10]{Hu}. Infinite rank alone leaves open whether it persists in
\(\Lambda_1(X)\) \cite[Proposition~10.6 and Remark~10.8]{Hu}.
In our example the unbounded dimensions of the regular quotients
already imply that \(s_1(X)\) is infinite by
\cite[Proposition~5.5 and Lemma~6.1]{Hu}, or by
Corollary~\ref{corollary:obstruction} and \cite[Theorem~1.5]{ChenHu}.
Theorem~\ref{theorem:lawson} gives a common integral left inverse
for the specified exterior products after passage to this quotient.
We prove the theorem and its corollary in Section~\ref{section:lawson}.

\subsection*{Method and related work}
Sections~\ref{section:spreads}--\ref{section:specialization} prove
Theorem~\ref{theorem:characters}. We use the isogeny method of Nori
\cite{Nori}, Totaro \cite{Totaro} and Diaz \cite{DiazNew} to obtain
infinite rank. For a different setting over \(\overline{\mathbb{Q}}\), Shnidman and
Sweeting \cite[Theorem~C]{ShnidmanSweeting} obtain infinite rational
rank for the Griffiths group of the cube of an elliptic curve under
arithmetic hypotheses. The integral estimate in Proposition~\ref{proposition:lattice}
is independent of the finite cover defining a cycle. Its proof tests
invariant lifts of residues against products of vanishing circles.
A related use of tori in cycle complements after ramified base change
appears in \cite[Theorem~2 and Sections~5--7]{Barez}.

Schoen \cite[Theorem~(0.2) and Proposition~(4.18)]{Schoen} studied injectivity of exterior products under
hypotheses on the fields of definition. For a related construction
modulo relations from Albanese kernels see
\cite[Theorem~C and Section~7]{Alderliefste}. Here one must construct
homomorphisms on the entire Chow subgroup and verify regularity on
every family. Sections~\ref{section:divisors}--\ref{section:regularity}
prove Theorem~\ref{theorem:extension}. The variation of quartics produces
a rational divisor on a threefold with integral degrees on curves.
In Section~\ref{section:pencil} the two rulings above each pair of nodes
control the images of product classes in integral homology. In
Section~\ref{section:relations} they determine the fractional parts
of the vertical coefficients up to pullbacks from the factors. The second calculation retains the information
at torsion points.

\subsection*{Conventions}
All products are over the indicated ground field. A subscript denoting a
field extension on a variety or a cycle means base change. For a
correspondence \(W\) on a product \(M\times N\) of smooth projective
varieties we write
\(W_*a=(\operatorname{pr}_N)_*(W\cdot\operatorname{pr}_M^*a)\),
where the maps are the projections. We use the same convention for the
action on cohomology. The transpose is denoted by \({}^tW\).
We use the intersection theory of \cite{Fulton}. Homology and cohomology
are singular unless indicated otherwise. For a smooth projective complex variety we identify the homology class
of a cycle with its cohomology class by Poincar\'e duality. We write
\(H^{p,q}\) for the Hodge summands, \(M(n)\) for the \(n\)-th Tate
twist of a Hodge structure \(M\), and \(M^\vee\) for its dual.
We suppress Tate twists in calculations with topological lattices.

\section{Cycle classes on finite covers}\label{section:spreads}

\subsection{The generic product}
Let \(F_0=\overline{\mathbb{Q}}\subset\mathbb{C}\) and \(S=Y(6)^3\),
where each factor is a connected component of the full level-six
modular curve over \(F_0\) with a fixed Weil pairing. Let
\(f\colon\mathcal{Y}\rightarrow S\) be the product of the three universal
elliptic curves and let \(\mathbb{V}\subset R^3 f_*\mathbb{Z}\) be the
tensor local system with fibre \(V\). Fix an algebraic closure
\(\Omega\) of the function field \(K=F_0(S)\) and write \(Y_\Omega\)
for the geometric generic fibre of \(f\).

For each finite extension of \(K\) in \(\Omega\) we use the normalization
\(U\) of a nonempty open subset of \(S\) in that extension, shrinking the
open so that the map is finite \'etale. We call such a connected model a
spread. We use complex points for topology and keep the notation
\(\mathbb{V}\) on every spread. In the directed limit
\[
 \mathcal{H}=\varinjlim_U H^1(U,\mathbb{V}_{\mathbb{Q}})
\]
all transition maps are injective. Indeed, shrinking induces a surjection
of fundamental groups, and first cohomology with local coefficients
agrees with first group cohomology. For finite \'etale maps the assertion
follows by rational transfer.

Write \(\mathcal{Y}_U=\mathcal{Y}\times_S U\). The rational idempotent
\(e=P/8\) cuts out just the row of fibre degree three in the Leray
spectral sequence. Consequently there is a canonical identification
\begin{equation}\label{equation:leray}
 eH^4(\mathcal{Y}_U,\mathbb{Q})=H^1(U,\mathbb{V}_{\mathbb{Q}}).
\end{equation}
A cycle representing \(z\in\operatorname{CH}^2(Y_\Omega)\) extends to a
cycle \(Z\) on some \(\mathcal{Y}_U\). Denote by \(\operatorname{cl}\)
the cycle class map and set
\[
 \Delta\colon\operatorname{CH}^2(Y_\Omega)\longrightarrow\mathcal{H},
 \qquad z\longmapsto [\operatorname{cl}(PZ)],\qquad G=\operatorname{im}\Delta.
\]
We use \eqref{equation:leray} here, since \(P^2=8P\).
The finitely many cycles and functions defining a rational equivalence
spread out on a common cover after shrinking. This proves independence
of the choices and additivity.

\subsection{Integral residues}
Let \(\mathcal{Z}\) be a relative union of curves containing the support
of \(PZ\). We may include all translates under the three involutions.
After shrinking and, if necessary, making a finite base change, we may
assume that the components are flat with geometrically irreducible fibres.
We shall also use unions of conjugate supports downstairs, where the
components may be permuted. Take a Whitney stratification over \(F_0\)
adapted to the support \cite[Lemma~3.1.9]{Arapura}. By generic smoothness
we can shrink over \(F_0\) so that every remaining stratum maps
submersively to the base. Thom's first isotopy lemma for the proper
ambient family makes the pair locally topologically trivial.

Let \(f_U\) denote the base change of \(f\) to \(U\). For
\(u\in U(\mathbb{C})\), write \(Y_u=f_U^{-1}(u)\) for its fibre at
\(u\) and \(\mathcal{Z}_u\) for the fibre of the support. Duality identifies
\(H^q_{\mathcal{Z}_u}(Y_u,\mathbb{Z})\) with
\(H_{6-q}(\mathcal{Z}_u,\mathbb{Z})\). The latter vanishes for \(q<4\)
and is free on the irreducible components for \(q=4\).
Pushing out the localization sequence by \(\pi\) gives an exact
sequence of local systems of free abelian groups. For its mixed Hodge
structure on each fibre see \cite[Section~2, p.~4]{Suzuki}. We write it as
\begin{equation}\label{equation:residues}
 0\longrightarrow\mathbb{V}\longrightarrow\mathcal{R}
 \longrightarrow\mathcal{L}\longrightarrow 0 .
\end{equation}
Its last two terms have fibres
\begin{align*}
 \mathcal{R}_u&=H^3(Y_u\setminus\mathcal{Z}_u,\mathbb{Z})/
     \ker\bigl(\pi\colon H^3(Y_u,\mathbb{Z})\rightarrow V\bigr),\\
 \mathcal{L}_u&=\ker\left(\bigoplus_{A}\mathbb{Z}[A]
       \longrightarrow H^4(Y_u,\mathbb{Z})\right),
\end{align*}
where \(A\) ranges over the irreducible curve components of
\(\mathcal{Z}_u\). We call the image in \(\mathcal{L}_u\) the residue.
Enlarging the support induces a map of sequences which is the identity on
\(\mathbb{V}\).

\begin{lemma}\label{lemma:connecting}
The connecting class of the residue \((PZ)_u\) in
\eqref{equation:residues} maps to \(\Delta(z)\) in \(\mathcal{H}\), up
to the sign convention for the connecting map.
\end{lemma}

\begin{proof}
Represent the class with support by a degree-four cocycle for the pair
\((\mathcal{Y}_U,\mathcal{Y}_U\setminus\mathcal{Z})\). It restricts to the indicated integral residue
on each fibre. Indeed the multiplicity on a component can be checked
at a general smooth point where the component family is transverse
to the fibre, by restricting its local orientation class.
On inverse images of contractible sets in a good
cover of \(U\), its absolute class vanishes by restriction to a fibre.
Choose absolute primitives there. On the complement of the support
these primitives are closed and lift the given residue, with a common
choice of sign. On overlaps their differences are closed on the ambient
space. After projection to \(V\) their fibre classes give the connecting
cocycle. These same differences represent the term of bidegree \((1,3)\)
in the \v{C}ech description of Leray, as is seen by subtracting the total
coboundary of the primitives. Applying \(e\) over \(\mathbb{Q}\) gives
\eqref{equation:leray}.
\end{proof}

We fix this sign so that the cocycle associated to a lift \(t\) is
\(g\mapsto gt-t\), where \(g\) acts by monodromy.

\section{Integrality on every spread}\label{section:integrality}

\begin{lemma}\label{lemma:invariant}
If \(w\in\mathcal{R}_u\otimes\mathbb{Q}\) is fixed by \(\pi_1(U,u)\)
on a spread \(U\) carrying \eqref{equation:residues} and its residue belongs to \(\mathcal{L}_u\), then
\(w\in\mathcal{R}_u\).
\end{lemma}

\begin{proof}
Choose an integral lift \(t_0\) of the residue. It suffices to pair
\(v=w-t_0\in V_{\mathbb{Q}}\) integrally with
\(W=\bigotimes_{i=1}^3 H_1(E_i,\mathbb{Z})\), where the \(E_i\) are the
fibre factors. A class in the third homology of the complement whose
image in compact homology belongs to \(W\) pairs with \(\mathcal{R}_u\),
since \(\ker\pi\) annihilates \(W\).

Parallel transport preserves the integral lattices. We may therefore
move the base point, shrink the open set and pass to a further finite
cover to test integrality. The level markings order the two-torsion, and a finite
extension removes the quadratic twists. We may therefore use Legendre
coordinates
\[
 y_i^2=x_i(x_i-1)(x_i-t_i),\qquad
 (t_1,t_2,t_3)\in B=(\mathbb{A}^1\setminus\{0,1\})^3.
\]
Our cover is finite \'etale over a dense open \(B^\circ\subset B\).
First transport to the shrunken open and lift to the further cover.
Fix one base point there above \(B^\circ\cap(0,1)^3\), common to all
eight paths below.
In factor \(i\) the inverse images of the intervals \([0,t_i]\)
and \([t_i,1]\) give circles \(d_{i,0}\) and \(d_{i,1}\). They meet
transversely once in a square-root coordinate at \(t_i\), so their
classes are an integral basis.

Fix \(c=(c_1,c_2,c_3)\in\{0,1\}^3\). The projection of the support on
all sheets to the coordinates \((t_1,t_2,t_3,x_2,x_3)\), with
\(x_2,x_3\) finite, has closure of dimension at most four. Indeed the
base has dimension three and the fibres have dimension at most one.
This projection places no restriction on the first elliptic factor,
even at infinity. Take a nonzero polynomial vanishing on the closure,
and a second nonzero polynomial in the \(t_i\) vanishing off \(B^\circ\)
in \(\mathbb{A}^3\). Expand both about the specified corner in the
variables \(t_i-c_i\) and \(x_j-c_j\) for \(j=2,3\). Choose positive
weights \(a_i,b_j\) with \(b_j<a_j\) so that distinct monomials in
either polynomial have distinct weights. This excludes finitely many
hyperplanes in an open cone. For all sufficiently small
\(\varepsilon>0\), on the product of circles
\[
 |t_i-c_i|=\varepsilon^{a_i}\quad(1\leq i\leq3),\qquad
 |x_j-c_j|=\varepsilon^{b_j}\quad(j=2,3)
\]
the least-weight term of each polynomial dominates uniformly in the
arguments. Both polynomials are therefore nowhere zero there.

Start with the \(t_i\) real in \((0,1)\) at the given distances.
A path from the original point can be chosen in \(B^\circ\) homotopic
in \(B\), relative to the endpoints, to the straight real path.
Thus the compact homology classes \(d_{i,c_i}\) are transported to
the corresponding real classes. For \(j=2,3\) the disc bounded by
the \(x_j\)-circle contains exactly the two branch points \(c_j,t_j\).
Its double cover is an annulus. Choose one boundary circle \(\delta_j\),
which represents \(d_{j,c_j}\) up to sign.

Keep \(t_2,t_3\) fixed and let \(t_1\) run around its circle. On every
sheet and throughout the loop we have
\[
 E_1\times\delta_2\times\delta_3\ \subset\ Y_u\setminus\mathcal{Z}_u ,
\]
where \(u\) now varies. After \(m>0\) turns the loop lifts to a closed
loop on the chosen sheet. The inclusions along it form a map of fibre
bundles, with fixed last two circles on the source. They induce a
morphism of homology local systems.

Write \(\delta_1=d_{1,c_1}\) and choose \(\beta_1\) meeting it once.
The Legendre monodromy adds \(\pm 2m\delta_1\) to \(\beta_1\) in
homology, since a full twist of the two labelled branch points lifts
to the square of a Dehn twist. Thus in the homology of the complement
the transport \(T\) satisfies
\[
 (T-1)[\beta_1\times\delta_2\times\delta_3]
       =\pm 2m[\delta_1\times\delta_2\times\delta_3].
\]
Pair with \(w\), transported along the chosen path. Invariance makes the
left side zero. Dividing the equality by \(2m\) over \(\mathbb{Q}\) shows
that \(w\) pairs to zero with the product. Subtracting the integral
lift \(t_0\) now shows that \(v\) pairs integrally with it. This last
pairing depends only on the compact homology class. Transport back to
the original point and vary \(c\). We compare only the images in the
homology of the compact fibre. No identification of the chosen lifts
in the complements is required. The eight images form a basis of
\(W\) up to signs. Integral duality with \(V\) proves the
claim.
\end{proof}

\begin{proposition}\label{proposition:lattice}
For every spread \(U\), inside \(\mathcal{H}\) one has
\[
 G\cap H^1(U,\mathbb{V}_{\mathbb{Q}})
 \ \subseteq\ \operatorname{im}\bigl(H^1(U,\mathbb{V})
                     \longrightarrow H^1(U,\mathbb{V}_{\mathbb{Q}})\bigr).
\]
The group \(G\) is free abelian.
\end{proposition}

\begin{proof}
Represent a class in the intersection by a rational cocycle \(c\) on
\(\pi_1(U)\). On a connected finite Galois cover of a shrinking
\(U^\circ\) its restriction agrees in cohomology with the connecting
class of a cycle by Lemma~\ref{lemma:connecting}. Let
\(\Lambda=\pi_1(U^\circ)\) and let \(N\) be the normal subgroup of
this cover. Use the union of the conjugate supports so that
\eqref{equation:residues} is defined on \(U^\circ\). Write \(c\) also
for its inflation to \(\Lambda\).

For an integral lift \(t\) of the residue on one sheet, equality of
classes on \(N\) gives a single \(v\in V_{\mathbb{Q}}\) such that
\(t'=t+v\) satisfies \((h-1)t'=c(h)\) for all \(h\in N\).
For \(g\in\Lambda\), define \(w_g=(g-1)t'-c(g)\). For \(h\in N\),
\[
 (h-1)w_g=g c(g^{-1}hg)-c(h)-(h-1)c(g)=0
\]
by the cocycle identity. Its residue is the difference of two integral
residues. Lemma~\ref{lemma:invariant} applied on the cover gives
\(w_g\in\mathcal{R}_u\). Hence
\[
 c(g)-(g-1)v=(g-1)t-w_g\in\mathcal{R}_u\cap V_{\mathbb{Q}}=V ,
\]
since \(\mathcal{L}_u\) is torsion-free. The same correction works for
all \(g\). Surjectivity of \(\Lambda\rightarrow\pi_1(U)\) gives the integral
cocycle on \(U\).

The field \(\Omega\) is countable, so we can enumerate \(G\).
Let \(G_n\) be its intersection with the rational span of the first
\(n\) elements. This span lies in the cohomology of one spread.
Since that spread has finite CW type, the inclusion just proved
makes \(G_n\) a finitely generated free abelian group. Each quotient
\(G_{n+1}/G_n\) is torsion-free by construction and finitely generated.
Splitting the successive inclusions proves freeness.
\end{proof}

\section{Nonvanishing and infinite rank}\label{section:rank}

\subsection{A trace calculation}
Diaz \cite[arXiv version, Section~5, (31)--(32)]{DiazNew} studies a projected
cycle arising from plane quartics. We use a correspondence between
Legendre curves and a double cover of the line. In computing its trace
we fix two elliptic factors as in the Kummer surface argument of
\cite[Section~3, p.~6, (6) and Lemma~3.2]{DiazOld}.

Over \(F_0\) consider the Legendre curves
\[
 E_a\colon y^2=x(x-1)(x-a),\qquad
 E_b\colon v^2=u(u-1)(u-b).
\]
Let \(B\) be the open in \((a,b,t)\)-space where \(a,b\notin\{0,1\}\),
\(t\neq 0\) and \(1,a,t,tb\) are pairwise distinct. For the third elliptic
curve take the smooth projective double cover \(\mathcal{T}\) of the
relative projective line \(\mathbb{P}^1_B\) with affine coordinate \(x\),
given by
\[
 w^2=t^{-3}(x-1)(x-a)(x-t)(x-tb).
\]
Take the branch section \(x=1\) as origin, so the covering involution
is inversion. On the open \(\mathcal{T}^\circ\) where \(x\) is finite
and \(xw\neq 0\), identify the first Legendre coordinate with \(x\)
and impose
\[
 u=x/t,\qquad yv=xw .
\]
This gives a finite \'etale double cover of \(\mathcal{T}^\circ\) obtained
by adjoining \(y\). Indeed \(y^2\) is a unit and \(v=xw/y\) satisfies
the second equation. Its source is an open of the product of the two
Legendre families over \((a,b)\)-space, with inverse given by \(t=x/u\)
and \(w=yv/x\). The equations define a closed immersion into the product
over \(\mathcal{T}^\circ\), since the immersion is proper over that base.
Let \(Z\) be its closure with multiplicity one in
\(E_a\times_B E_b\times_B\mathcal{T}\). This is an integral cycle of
codimension two dominating \(B\).

\begin{lemma}\label{lemma:nonzero}
The class \(\operatorname{cl}(PZ)\) is nonzero in
\(H^4(E_a\times_B E_b\times_B\mathcal{T},\mathbb{Q})\).
After a finite base change the geometric generic fibre of \(Z\)
has nonzero image under \(\Delta\).
\end{lemma}

\begin{proof}
Fix \(a=2,b=3\) and let \(t\) vary. Write \(A\) for the product of the
two fixed Legendre curves and let \(U\)
be the resulting open surface in \(\mathcal{T}^\circ\).
On \(U\times A\) the restricted cycle is the correspondence
\[
 U\xleftarrow{\,q\,} A^\circ\xrightarrow{\,j\,} A ,
\]
where \(j\) is a dense open immersion and \(q\) is finite \'etale of
degree two with deck involution \(\tau=(-1,-1)\). The restriction has
multiplicity one because the source on this open is smooth over
\((a,b)\)-space. For \(0\neq\eta\in H^{2,0}(A)\) the projection formula
in ordinary cohomology gives
\[
 (\operatorname{pr}_U)_*
   \bigl(\operatorname{cl}(Z)\smile\operatorname{pr}_A^*\eta\bigr)
       = q_*j^*\eta .
\]
The map \(\operatorname{pr}_U\) is proper, and \(q_*\) is the unnormalized
trace. Inversion on any two factors preserves the correspondence, so
\(PZ=4(Z-\iota_1^*Z)\). Inversion on the first factor negates \(\eta\).
For \(PZ\) the right side thus becomes \(8q_*j^*\eta\). Its pullback is
\[
 8(1+\tau^*)j^*\eta=16j^*\eta\neq 0 .
\]
Indeed the kernel of restriction from \(H^2(A,\mathbb{C})\) is spanned
by classes of curves in \(A\setminus A^\circ\), by duality with
\(H_2(A\setminus A^\circ,\mathbb{C})\). These classes have type \((1,1)\).
This detects a nonzero class of \(PZ\) on the total family over \(B\).

By the argument of \eqref{equation:leray} the class lies in degree one
on the base with coefficients in the tensor local system. It remains
nonzero after shrinking \(B\) and passing to a finite \'etale cover.
The first two \(j\)-invariants are independent. A cross ratio for the
third double cover is
\[
 \frac{(1-t)(a-tb)}{(1-tb)(a-t)} .
\]
Over \(F_0(a,b)\) it has a zero at \(t=1\) and a pole at \(t=a\),
so the third \(j\)-invariant is nonconstant in \(t\). Choose level-six
markings with the prescribed pairings on a connected finite \'etale
cover of \(B\). Its map to \(S\) is dominant and generically finite,
hence finite \'etale over a dense open after shrinking. Embed its
function field over \(K\) into \(\Omega\). The geometric generic
cycle now gives a nonzero element of \(G\).
\end{proof}

\subsection{Isogenies and the field of definition}

\begin{proposition}\label{proposition:rank}
The rational vector space \(G_{\mathbb{Q}}\) is infinite dimensional.
\end{proposition}

\begin{proof}
The group \(\operatorname{Gal}(\Omega/K)\) acts on \(\mathcal{H}\).
For a finite extension \(L/K\) in \(\Omega\), an automorphism
\(\sigma\) induces a map from the normalization in \(\sigma L\) to
the normalization in \(L\) over a common open. Pullback gives the
action, compatibly with transition maps. It preserves \(G_{\mathbb{Q}}\)
by naturality of cycle classes. Every vector has open stabilizer.

Suppose \(G_{\mathbb{Q}}\) were finite dimensional. Intersecting the
stabilizers of a basis gives an open normal kernel, with finite
Galois fixed field \(L/K\). Let \(\mathcal{B}\subset S\) be the branch locus
of the normalization in \(L\). We claim that
\begin{equation}\label{equation:branch}
 a^{-1}(\mathcal{B})=b^{-1}(\mathcal{B})
\end{equation}
for both projections \(a,b\colon T\rightarrow S\) of any connected component
of a product of modular isogeny correspondences.

In each factor independently take all isogenies of a given positive
degree \(n_i\) with full level-six structures of the prescribed pairings
on source and target. Over a marked source the choices are a subgroup
of order \(n_i\) in the \(n_i\)-torsion and a level structure on its
quotient. They form a finite \'etale scheme in characteristic zero.
Duality gives the same assertion for the target map. Both projections
are therefore finite \'etale, and the isogenies exist over \(T\).

Fix an algebraic closure \(\Omega_T\) of the function field
\(K_T=F_0(T)\). Extend
the two embeddings of \(K\) to isomorphisms \(\Omega\rightarrow\Omega_T\).
Denote the extensions by \(a^\sharp\) and \(b^\sharp\). For either
embedding the system of finite extensions containing \(K_T\) is
cofinal by taking composita. Thus the representation over \(K_T\)
is a restriction of our representation. For \(a\) its kernel is
\(\operatorname{Gal}(\Omega_T/K_Ta^\sharp(L))\), and similarly for \(b\).
Since \'etale base change preserves normality, the normalization in
each kernel field is a component of the corresponding base change
of the normalization over \(S\). Its branch locus is the
full inverse image of \(\mathcal{B}\). Indeed the non-\'etale locus commutes
with \'etale base change and the Galois group permutes the components
transitively over \(T\), as can be checked on the generic fibre.

Pullback by the product isogeny identifies the two rational tensor
local systems and their limits of first cohomology. It carries the
projected cycle classes into the corresponding space for the source
and commutes with the action over \(K_T\). Pullback by the dual
isogenies gives the reverse inclusion, since the composite acts on
the tensor local system by the nonzero scalar \(n_1n_2n_3\).
The two restricted representations therefore have the same kernel.
This proves \eqref{equation:branch}.

If \(\mathcal{B}(\mathbb{C})\) contained a triple, it would contain every triple
independently isogenous to it, with arbitrary markings. Each isogeny
class is infinite. For example the periods \(1,m\tau\), with
\(\operatorname{Im}\tau>0\) and \(m\) a positive integer, give
commensurable lattices whose moduli are distinct for all large \(m\).
A modular transformation with nonzero lower left entry sends \(m\tau\)
to height at most \(1/(m\operatorname{Im}\tau)\), and the others
preserve height. The product of three infinite subsets of the modular
curves is Zariski dense. It follows that \(\mathcal{B}\) is empty.

Write \(S_L\) for the resulting finite \'etale cover of \(S\).
Every member of \(G_{\mathbb{Q}}\) is represented by a cycle
with rational coefficients defined over \(L\). Indeed, over a finite Galois extension of \(L\) where a
representative is defined, its conjugates have the same class in
\(\mathcal{H}\). Their average descends by pushforward divided by the
degree. Closing the descended cycle on the full family over \(S_L\)
and applying \(P\) shows by \eqref{equation:leray} that its class comes
from \(H^1(S_L,\mathbb{V}_{\mathbb{Q}})\).

This group is zero. Every finite-index subgroup of the product of the
three fundamental groups contains a product of finite-index subgroups,
obtained by intersecting with the factors. Hence a finite product cover
dominates \(S_L\) analytically. On each covered modular curve the
standard representation has no invariants, since a finite-index
subgroup contains powers of upper and lower unipotents with distinct
fixed lines. K\"unneth for the external tensor product gives vanishing
in degree one on the product cover. Transfer gives vanishing on \(S_L\),
contradicting Lemma~\ref{lemma:nonzero}.
\end{proof}

\section{A single complex fibre}\label{section:specialization}

\begin{proof}[Proof of Theorem~\ref{theorem:characters}]
On a spread of \(z\) the family of Abel--Jacobi values
\(\pi\operatorname{AJ}_{Y_u}((PZ)_u)\) is a holomorphic normal function
after shrinking. Its topological invariant, with rational coefficients,
maps to \(\Delta(z)\). To specify the integral structure, apply the
relative homology description of the normal function
\cite[Sections~2.1--2.4]{Hain} to the support of \(PZ\).
Here \(\mathcal{Z}\) is the reduced support of \(PZ\).
Under duality \(H_3(Y_u,\mathcal{Z}_u;\mathbb{Z})(-1)\) identifies with
\(H^3(Y_u\setminus\mathcal{Z}_u,\mathbb{Z})(2)\). Pulling the original localization
sequence back along \(1\mapsto(PZ)_u\) and pushing out by the integral
projection \(\pi\) gives the pullback of \eqref{equation:residues}
along the same residue, with the indicated twist. The kernel of \(\pi\)
is a saturated Hodge substructure, so this pushout is taken in integral
mixed Hodge structures. The connecting
class is the topological invariant, so Lemma~\ref{lemma:connecting}
gives the assertion. In particular an identically zero section implies
\(\Delta(z)=0\).

All spreads and cycles in this construction are defined over the
countable field \(F_0\). For each cycle choose such a spread. Exclude
from \(S(\mathbb{C})\) the images of the zero loci of all sections
which are not identically zero. Each locus is a proper analytic subset
of a connected spread and its image has measure zero because the
map is locally biholomorphic. Exclude also the proper closed subsets
of \(S\) defined over \(F_0\).

On a countable atlas of simply connected period charts, exclude in
addition the loci where a nonscalar rational endomorphism of the
constant vector space \(V_{\mathbb{Q}}\) preserves \(H^{3,0}\).
These are proper analytic loci. The three holomorphic lines vary
independently and their tensor lines are Zariski dense in the Segre
variety. This irreducible variety spans the tensor space and cannot lie
in the finite union of the proper projective eigenspaces of a nonscalar
endomorphism. Outside the excluded loci \(V_{\mathbb{Q}}\) is simple,
since polarizability would otherwise give a nonscalar Hodge projector.

Choose a point outside this countable union of null sets. Its embedding
of \(K\) into \(\mathbb{C}\) extends to \(\Omega\). Write \(F\) for the
image, identify \(\Omega\) with \(F\) via this embedding, and
write \(Y/F\) for the corresponding product. For every
\(z\in\operatorname{CH}^2(Y)\) we have
\[
 \nu(z_{\mathbb{C}})=0\quad\Longrightarrow\quad\Delta(z)=0 .
\]
Indeed an accidental zero on any sheet of the spread was excluded.
This implication already gives the surjection
\(\nu(z_{\mathbb{C}})\mapsto\Delta(z)\) from the image on cycles over
\(F\) to \(G\) needed for the main theorem.

To identify the entire projected image in
Theorem~\ref{theorem:characters}, we now prove injectivity.
Suppose that \(\Delta(z)=0\).
By \eqref{equation:leray} and injectivity of the transition maps,
\(\operatorname{cl}(PZ)=0\) in \(H^4(\mathcal{Y}_U,\mathbb{Q})(2)\).
By localization the class of \(PZ\) with support in \(\mathcal{Z}\)
lifts to \(H^3(\mathcal{Y}_U\setminus\mathcal{Z},\mathbb{Q})(2)\).
For \(u\in U(\mathbb{C})\), let \(I\) be the image of this entire
cohomology group in \((\mathcal{R}_u\otimes\mathbb{Q})(2)\) by restriction
to the fibre followed by projection. Functoriality and strictness
make \(I\) a mixed Hodge substructure
\cite[Theorems~2.3.5 and~3.2.5(iii)]{Deligne}.
Monodromy fixes \(I\) pointwise. Since \(\pi_1(U,u)\) has finite-index
image in \(\pi_1(S)\), the unipotent argument of
Proposition~\ref{proposition:rank} gives \(I\cap V_{\mathbb{Q}}(2)=0\).
Thus the residue map embeds \(I\) into
\((\mathcal{L}_u\otimes\mathbb{Q})(2)\), a Hodge structure of type
\((0,0)\) by the description of the support group in terms of
component classes \cite[Section~2, p.~4]{Suzuki}.

Let \(w\) be the image of the lift in \(I\). Its residue is
\((PZ)_u\) by compatibility of the supported class with restriction
as in Lemma~\ref{lemma:connecting}. Since this residue is integral
and \(w\) is invariant, Lemma~\ref{lemma:invariant} makes \(w\)
itself integral. Since \(w\) has type \((0,0)\), the map
\(1\mapsto(w,1)\) splits the pullback extension of integral mixed
Hodge structures. Hence the projected normal function vanishes at
\(u\) by \cite[Sections~2.1--2.2]{Hain}. Taking the point specified by the
embedding yields \(\nu(z_{\mathbb{C}})=0\).

We record a consequence of simplicity valid for every \(Y\) in
Theorem~\ref{theorem:extension}. Algebraically trivial classes are
generated by images of degree-zero divisors on smooth projective curves
under correspondences \cite[Theorem~1]{ACVcurves}. For any such curve
\(C\) the projected map of Hodge structures
\(H^1(C,\mathbb{Q})(-1)\rightarrow V_{\mathbb{Q}}\) vanishes. Indeed its image
has no component of type \((3,0)\), whereas \(V_{\mathbb{Q}}\) is simple
and has such a component. The induced homomorphism of tori is therefore
zero. Functoriality \cite[p.~813]{Vial} shows that \(\nu\) kills
algebraic equivalence over \(\mathbb{C}\).

Every cycle on \(Y_{\mathbb{C}}\) is algebraically equivalent to one
over \(F\). Spread its components as flat families over a smooth integral
finitely generated \(F\)-base and specialize at an \(F\)-point. The base
remains connected over \(\mathbb{C}\) since \(F\) is algebraically closed.
Thus the isomorphism just obtained has domain \(\Gamma_Y\).
By Propositions~\ref{proposition:lattice} and~\ref{proposition:rank}
the group \(G\) is free of countably infinite rank.

Choose lifts of a basis to cycles over \(F\). To make them homologically
trivial, apply the exterior product of the integral correspondences
\[
 \Pi_i=\Delta_{E_i}-[0_i]\times E_i-E_i\times[0_i],
\]
where \(0_i\) is the origin. Their exterior product \(\Pi\) acts as
zero on \(H^4(Y,\mathbb{Z})\), since each factor projects to \(H^1\).
Moreover \(P\circ\Pi=P\) as integral Chow correspondences because
inversion fixes both axis terms on each factor. Thus \(\Pi_*\) preserves
\(\nu\). Denote the resulting lifts by \(z_j\).
Their images in the Griffiths group define a section of the surjection
to \(G\). This proves the theorem.
\end{proof}

\section{Divisors associated with families of quartics}\label{section:divisors}

We now prove Theorem~\ref{theorem:extension}. Fix \(F,Y,d,k,D,\chi\)
as in its statement. Write \(X=D\times Y_k\) and
\(\lambda=\chi\circ\nu\) on \(\operatorname{CH}^2(Y_{\mathbb{C}})\).
We work over \(k\) for the construction of homomorphisms and over
\(\mathbb{C}\) for cohomology and intersection numbers.

\subsection{The mixed divisor class}
Let \(C/k\) be a smooth connected projective curve and take
\(W\in\operatorname{CH}^3(C\times X)\). Write \(W_*\) for its action
from \(C\) to \(X\), and \(W_\natural\) for its action from \(C\times D\)
to \(Y_k\), extending scalars when needed. There is a unique rational
numerical divisor class \(L_W\) on \((C\times D)_{\mathbb{C}}\) such that
\begin{equation}\label{equation:numerical}
 L_W\cdot a=\lambda(W_\natural a)
 \qquad\bigl(a\in\operatorname{CH}_1((C\times D)_{\mathbb{C}})\bigr).
\end{equation}
Indeed a numerically trivial divisor is algebraically trivial up to
torsion. Correspondences preserve algebraic equivalence, and \(\lambda\)
annihilates it. The assertion follows by nondegeneracy of the intersection
form on the rational N\'eron--Severi group.

The mixed part of \(L_W\) defines
\(h_W\in\operatorname{Hom}_k(J(C),J(D))\otimes\mathbb{Q}\).
We recall the convention. A line bundle \(L\) on the product induces
the map sending a degree-zero divisor \(\sum_\ell n_\ell[c_\ell]\) to
\(\bigotimes_\ell (L|_{\{c_\ell\}\times D})^{\otimes n_\ell}\).
By see-saw and the normalized Poincar\'e bundle, line bundles modulo
pullbacks from the two curves identify with homomorphisms of the
Jacobians. Algebraically trivial bundles have zero mixed map, so this
description applies to rational numerical classes. Homomorphisms of
abelian varieties are unchanged by algebraically closed extensions
by rigidity. For \(v\in H_1(C,\mathbb{Z})\) and \(u\in H_1(D,\mathbb{Z})\),
identify the homology lattices of the curves with those of their
Jacobians via Abel maps. Evaluation of \(c_1(L)\) on \(v\times u\)
is, up to orientation, the intersection of the image of \(v\) under
the mixed map with \(u\). This is the universal evaluation pairing
of the Poincar\'e bundle under the principal polarization of \(J(D)\).

\subsection{Variation in the full parameter space}
Finitely many curves \(C\), cycles representing the correspondences
\(W\) and marked points on the curves are defined over a common finite
extension of \(F(d)\). We may enlarge this extension to include the
fields of definition of the subvarieties and rational functions
realizing any prescribed finite set of rational equivalences over \(k\).
We spread them out over a smooth connected variety \(S'\) finite
\'etale over an open of the smooth quartic locus in \(\mathbb{P}^{14}_F\).
The given embedding into \(\mathbb{C}\) specifies a point \(s\) above \(d\)
which belongs to every nonempty open defined over \(F\).
Identities on the generic fibre thus hold on the total space after
shrinking over \(F\), by the description of Chow groups of the generic
fibre as a direct limit. We perform this step before restricting to a
pencil and then extend scalars to \(\mathbb{C}\).

For one pair \(C,W\), write \(\mathcal{C}',\mathcal{D}'\) for the smooth
projective families over \(S'\). Let \(M\) be a smooth projective
compactification of \(\mathcal{C}'\times_{S'}\mathcal{D}'\) and
\(\mathcal{W}\) an extension of the spread to \(M\times Y_{\mathbb{C}}\).
Take a smooth connected curve mapping to \(S'\) through \(s\) and
a smooth projective threefold \(Q\) compactifying the pulled-back
product over an open of the curve containing the chosen point.
Let \(\widetilde{W}\in\operatorname{CH}^3(Q\times Y_{\mathbb{C}})\)
extend the pulled-back family. We allow arbitrary such extensions.

\begin{lemma}\label{lemma:variation}
The map \(({}^t\widetilde{W})_*\colon H^3(Y,\mathbb{Q})\rightarrow H^3(Q,\mathbb{Q})\)
vanishes on \(V_{\mathbb{Q}}\).
\end{lemma}

\begin{proof}
By simplicity it suffices to kill
\(V^{3,0}=V_{\mathbb{C}}\cap H^{3,0}(Y)\).
For \(\omega\) in this line let
\(\alpha=({}^t\mathcal{W})_*\omega\in H^0(M,\Omega_M^3)\).
We show that \(\alpha\) has at least two base differentials over \(S'\).

At any \(s'\in S'\) let \(Z=C'\times D'\) be the product fibre and
\(A=T^*_{s'}S'\). The cotangent sequence on \(Z\) has subbundle
\(A\otimes\mathcal{O}_Z\) and quotient \(\Omega_Z^1\).
As \(Z\) is a surface, the exterior cube modulo terms with three base
differentials gives
\[
 0\longrightarrow \bigwedge^2 A\otimes\Omega_Z^1
 \longrightarrow \Omega_M^3|_Z/(\bigwedge^3 A\otimes\mathcal{O}_Z)
 \longrightarrow A\otimes K_Z\longrightarrow 0 ,
\]
where \(K_Z\) denotes the canonical bundle of \(Z\), and we use the
same convention for curves. The image of \(\alpha\) in
\(A\otimes H^0(Z,K_Z)\) belongs to the kernel of the connecting map.
This map is alternating contraction with the Kodaira--Spencer class.
Indeed, comparing two local splittings replaces one relative differential
by the extension cocycle and wedges the resulting base factor with the
one already present.

Project \(H^1(Z,\Omega_Z^1)\) to
\(H^0(C',K_{C'})\otimes H^1(D',\mathcal{O}_{D'})\).
The variation of \(C'\) contributes to the distinct summand
\(H^1(C',\mathcal{O}_{C'})\otimes H^0(D',K_{D'})\), so only the variation
of \(D'\) survives. Let \(U=H^0(D',K_{D'})\) and denote its dual
by \(U^\vee\). The map
\(T_{s'}S'\rightarrow\operatorname{Sym}^2 U^\vee\) is surjective.
Indeed \(K_{D'}=\mathcal{O}_{D'}(1)\). The Euler sequence restricted to
\(D'\) gives \(H^1(D',T_{\mathbb{P}^2}|_{D'})=0\), since the dual of
the map from \(H^1(D',\mathcal{O}_{D'})\) to \(H^1(D',K_{D'})^{\oplus3}\)
sends the standard basis to the coordinate sections. The normal sequence
and restriction of quartic forms therefore give all infinitesimal
deformations. By Serre duality the dual of contraction is multiplication
\(\operatorname{Sym}^2 U\rightarrow H^0(D',K_{D'}^{\otimes2})\), an isomorphism
since both dimensions are six and no conic contains \(D'\).

In a basis of \(U\) the resulting symmetric matrix of covectors
\((\omega_{ij})\) has six independent entries in \(A\). For each
coefficient in a basis of \(H^0(C',K_{C'})\), the component with one
base differential gives \(a_1,a_2,a_3\in A\) satisfying
\[
 \sum_{i=1}^3 a_i\wedge\omega_{ij}=0\qquad(1\leq j\leq 3).
\]
Extend the six entries to a basis of \(A\). For each basis vector
\(\eta\), choose a column \(j\) which does not contain it. This is
possible even for an off-diagonal entry. The coefficient of
\(\eta\wedge\omega_{ij}\) is, up to sign, the \(\eta\)-coordinate of
\(a_i\), since the entries in that column are distinct. Thus every
\(a_i\) vanishes. This proves the assertion about \(\alpha\), which
therefore pulls back to zero over a curve.

Resolve the rational map \(Q\dashrightarrow M\) by
\(a\colon\widehat{Q}\rightarrow Q\), an isomorphism on the given open, and
\(b\colon\widehat{Q}\rightarrow M\). Take the extension
\((a\times\operatorname{id}_{Y_{\mathbb{C}}})_*
 (b\times\operatorname{id}_{Y_{\mathbb{C}}})^*\mathcal{W}\). For this extension
the assertion follows by the projection formula, since the pullback
of \(\alpha\) vanishes on a dense open. By localization the difference
from \(\widetilde{W}\) is represented by cycles projecting into the
boundary of \(Q\). On a resolution of each such three-dimensional cycle
every \((0,3)\)-form from \(Q\) pulls back to zero, since the projection
has rank at most two. Pairing with these forms shows that the difference
acts trivially on \(\omega\).
\end{proof}

\begin{proposition}\label{proposition:divisor}
There is a rational divisor \(L\) on \(Q\) restricting to \(L_W\)
numerically on the chosen fibre and satisfying
\begin{equation}\label{equation:degrees}
 L\cdot a=\lambda(\widetilde{W}_*a)\in\mathbb{Z}
 \qquad\text{for every integral curve }a\subset Q .
\end{equation}
\end{proposition}

\begin{proof}
Let \(a\) be a one-cycle with integer coefficients whose rational
homology class is zero. Some positive multiple \(na\) is integrally homologically trivial.
By Lemma~\ref{lemma:variation} and duality, \(P\widetilde{W}_*\)
vanishes from \(H^3(Q,\mathbb{Q})\) to \(H^3(Y,\mathbb{Q})\).
Indeed \(P\) is self-adjoint and the pairing on \(V_{\mathbb{Q}}\)
is nondegenerate. The induced homomorphism of intermediate Jacobians
is zero. By Abel--Jacobi functoriality \cite[p.~813]{Vial},
\(\nu(\widetilde{W}_*(na))=0\). It follows that
\(n\lambda(\widetilde{W}_*a)=0\) in \(\mathbb{Z}\).

The functional consequently factors through rational curve classes in
\(H^4(Q,\mathbb{Q})\). Write \(\operatorname{NS}(Q)\) for the N\'eron--Severi group of \(Q\).
For an ample class \(H\), hard Lefschetz identifies
these classes with \(H\smile\operatorname{NS}(Q)_{\mathbb{Q}}\).
Indeed the inverse image of a curve class has type \((1,1)\) and is
algebraic by the Lefschetz \((1,1)\) theorem. Conversely an intersection
of divisors is algebraic. Nondegeneracy of the Hodge index pairing
with \(H\) represents the functional by a rational divisor \(L\).
The projection formula on curves in the chosen fibre gives
\eqref{equation:numerical} for its restriction.
\end{proof}

\section{Integral homology over a pencil}\label{section:pencil}

Choose a general Lefschetz pencil of plane quartics through
\(D_{\mathbb{C}}\). Its base locus is transverse and every singular member
is irreducible with one ordinary node. Indeed the loci of reducible
quartics, of quartics with two distinct singular points and of quartics
with a degenerate quadratic term at a singular point have codimension at
least two. At a specified point singularity imposes three independent
linear conditions and degeneracy one more, while two specified distinct
points impose six conditions for singularity. The discriminant is smooth
at a one-node quartic, and projection from a smooth member is generically
\'etale there. The pencil surface is the blowup of \(\mathbb{P}^2\) at
the base points and has sections. The vanishing circles along paths to the
critical values generate \(H_1(D,\mathbb{Z})\) integrally by the second
Lefschetz theorem applied to the quartic Veronese embedding
\cite[Theorem~3]{Catanese}, since \(H_1(\mathbb{P}^2,\mathbb{Z})=0\).

Lift the pencil to \(S'\) on the component through \(s\), then complete
and normalize. After a common finite cover by a smooth connected
projective curve \(R\), the finitely many families of parameter curves
and the quartics have regular projective semistable models
\(\mathcal{C}_j\rightarrow R\) and \(f\colon\mathcal{D}\rightarrow R\).
Here we use semistable reduction \cite[Tag~0CDN]{Stacks} at the
finitely many missing points, taking a normal closure of the compositum
of the field extensions. Conjugacy of places gives reduction above every
missing point. The local models spread to neighbourhoods and glue to
the smooth families after shrinking the punctured neighbourhoods.
We keep the given families near a chosen \(r_0\) over \(s\).
The surface \(\mathcal{D}\) is the resolution of the base change of the
pencil, and \(f\) has a section \(\sigma\). Marked points extend to
sections by properness. A section avoids the nodes, since two functions
vanishing at a point cannot have product a uniformizer.

We may arrange that each irreducible component of a fibre is smooth.
Ramify further over nodal fibres, for instance by adjoining square roots
of functions with simple zeros there. The resolution of a base-changed
node \(zw=t^m\), with \(t\) a parameter on \(R\), inserts a chain of
\(m-1\) rational curves and separates the branches of a self-node for
\(m\geq 2\). Its charts are
\begin{equation}\label{equation:charts}
 ab=t,\qquad z=t^{i-1}a,\qquad w=t^{m-i}b,\qquad 1\leq i\leq m .
\end{equation}
These are the charts of the successive point blowups
\cite[Tags~0CDC, 0CDD and 0CDE]{Stacks}. The surfaces are projective.
Indeed a horizontal curve through a smooth point on each component
is obtained by closing a local transversal. The sum of such curves
over the singular fibres, with a horizontal divisor added if necessary,
has positive degree on every fibre component. It is relatively ample
by \cite[Tags~0B5Y and 0D2S]{Stacks}.

\begin{lemma}\label{lemma:restriction}
The inclusion \(D_{\mathbb{C}}\hookrightarrow\mathcal{D}\) induces zero
on \(H_1(-,\mathbb{Z})\). Every numerically trivial line bundle on
\(\mathcal{D}\) restricts trivially to \(D_{\mathbb{C}}\).
\end{lemma}

\begin{proof}
Perturb the interiors of the vanishing paths away from additional branch
values and bad fibres, preserving their homotopy classes in the smooth
locus of the pencil. Lift them starting at \(r_0\). In a terminal chart
\eqref{equation:charts}, take the lifted radius to be positive real.
The disc given by
\[
 a=\sqrt t\,\exp(\sqrt{-1}\theta),\qquad
 b=\sqrt t\,\exp(-\sqrt{-1}\theta),\qquad 0\leq t\leq\varepsilon
\]
bounds a circle winding once in the original neck, as \(z=t^{i-1}a\).
Transporting back shows that each generating vanishing circle bounds
integrally on \(\mathcal{D}\), independently of the ramification index.

For a smooth connected complex projective variety \(Z\), the Kummer
sequence identifies \(\operatorname{Pic}(Z)[n]\) with
\(\operatorname{Hom}(H_1(Z,\mathbb{Z}),\mu_n)\), where \(\mu_n\) is the
group of \(n\)-th roots of unity. Thus restriction kills torsion,
and it kills \(\operatorname{Pic}^0(\mathcal{D})\) by density of torsion.
A numerically trivial line bundle has a positive power in
\(\operatorname{Pic}^0(\mathcal{D})\). Dividing by a root of this power
in that group reduces to the torsion case.
\end{proof}

Suppress the index \(j\). Let \(Q\rightarrow P_0=\mathcal{C}\times_R\mathcal{D}\)
be the blowup at the pairs of nodes. These are precisely the singular
points of \(P_0\), with local equation \(xy=zw\). The blowup is smooth.
Each exceptional divisor is a quadric
\(\mathbb{P}^1\times\mathbb{P}^1\) with normal bundle
\(\mathcal{O}(-1,-1)\) \cite[Section~3.1]{Zhang}. Write \(E\) for their union.
The smooth fibre over \(r_0\) is \((C\times D)_{\mathbb{C}}\).

\begin{lemma}\label{lemma:cross}
For \(v\in H_1(C,\mathbb{Z})\) and \(u\in H_1(D,\mathbb{Z})\), the image
of \(v\times u\) in \(H_2(Q,\mathbb{Z})\) is an integral linear
combination of ruling lines on \(E\).
\end{lemma}

\begin{proof}
It suffices to take \(u\) a generating vanishing circle.
First work on \(P_0\). Transport both curves along the same lifted path
as in Lemma~\ref{lemma:restriction}. In the smooth fibre over the start
of the last radial segment, deform the transported vanishing circle
within the annulus to the core circle of a terminal chart. This is
possible because both circles wind once in the original neck.
Over this segment collapse both families to their central fibres. To make the synchronization explicit,
in each chart \(ab=t\) with \(|a|,|b|\leq\varepsilon\) and
\(0<t\leq t_*<\varepsilon^2\), keep \(\arg a\) and
\[
 s=\frac{|a|^2-|b|^2}{\varepsilon^2-t^2/\varepsilon^2}
\]
fixed as \(t\) decreases to zero. The two squared moduli are
\(\bigl(\sqrt{h^2+4t^2}\pm h\bigr)/2\) with
\(h=s(\varepsilon^2-t^2/\varepsilon^2)\). Both tend to zero as
\((s,t)\rightarrow(0,0)\), independently of the angle. The core circle
therefore contracts to the node. On each boundary the nonzero outer
coordinate is fixed. Extend the lift of the radial field given by the formula across
the boundary collars, where the outer coordinate stays nonzero.
A partition of unity joins it to a smooth lift on the complement
of the necks.
These collapses give a homotopy in the fibre product. The terminal map
on \(C\times S^1\) factors through the projection to \(C\), so the cross class is zero
in \(H_2(P_0,\mathbb{Z})\).

Let \(\Sigma\) be the finite singular set. Blowdown induces an isomorphism
\(H_2(Q,E;\mathbb{Z})\rightarrow H_2(P_0,\Sigma;\mathbb{Z})\), since the pairs
are triangulable and the quotient spaces obtained by collapsing their
closed subsets are homeomorphic. By exactness, the cross class lies in
the image of \(H_2(E,\mathbb{Z})\), which is generated by the classes
of the two rulings on each quadric. If \(E\) is empty the class already vanishes on \(Q\).
\end{proof}

\begin{corollary}\label{corollary:integral}
The class \(h_W\) is induced by a homomorphism of abelian varieties
over \(k\).
\end{corollary}

\begin{proof}
Extend the correspondence on the smooth open by closure on
\(Q\times Y_{\mathbb{C}}\). Proposition~\ref{proposition:divisor} makes
the degrees of \(L\) integral on every ruling line. Lemma~\ref{lemma:cross}
gives integral periods of \(L_W\) on all \(v\times u\). The
Poincar\'e pairing and unimodularity of the intersection form on
\(H_1(D,\mathbb{Z})\) imply that \(h_W\) preserves integral lattices.
If \(nh_W\) is an actual homomorphism, it therefore kills \(J(C)[n]\).
In characteristic zero this can be checked on complex points. Thus
\(nh_W\) factors over \(k\) through the quotient
\([n]\colon J(C)\rightarrow J(C)\).
\end{proof}

\section{Relations among points}\label{section:relations}

\begin{proposition}\label{proposition:relations}
Let \(C_j/k\) be finitely many smooth connected projective curves,
\(W_j\in\operatorname{CH}^3(C_j\times X)\) and
\(x_j=\sum_\ell n_{j\ell}[c_{j\ell}]\) degree-zero divisors on \(C_j\).
If \(\sum_j W_{j*}x_j=0\) in \(\operatorname{CH}^3(X)\), then
\(\sum_j h_{W_j}([x_j])=0\) in \(J(D)(k)\).
\end{proposition}

\begin{proof}
As in Section~\ref{section:divisors}, spread out the curves \(C_j\),
the correspondences \(W_j\), the points \(c_{j\ell}\) and an auxiliary
base point on each \(C_j\) over a common base \(S'\), together with
the rational equivalence expressing \(\sum_j W_{j*}x_j=0\).
Write \(\mathcal{W}_j\) for the spread correspondences and
\(\tau_{j\ell}\) for the marked sections. After shrinking over \(F\)
the relation
\[
 \sum_{j,\ell}n_{j\ell}
 (\tau_{j\ell}\times\operatorname{id}_{\mathcal{D}'}
                 \times\operatorname{id}_{Y_{\mathbb{C}}})^*\mathcal{W}_j=0
 \quad\text{in }\operatorname{CH}^3(\mathcal{D}'\times Y_{\mathbb{C}})
\]
holds on the total space, where the product with \(\mathcal{D}'\) is taken over \(S'\) and
all varieties have been extended to \(\mathbb{C}\).
It therefore pulls back to the common smooth open of the covering
curve \(R\). The maps between smooth varieties are local complete
intersection morphisms, so compatibility with the sections follows
from functoriality of refined pullbacks \cite[Tag~0FF5]{Stacks}.
No flatness of the map from the pencil to \(S'\) is required.

Write \(Q_j\) for the resolved products, \(\widetilde{W}_j\) for the
extensions and \(L_j\) for the rational divisors of
Proposition~\ref{proposition:divisor}. The marked sections induce maps
\(i_{j\ell}\colon\mathcal{D}\rightarrow Q_j\) missing the exceptional quadrics.
We use additive notation for line bundles and their pullbacks.

\smallskip
\noindent\emph{A numerical equality on the surface.}
By localization \cite[Tag~02RX]{Stacks}, the cycle
\[
 Z=\sum_{j,\ell}n_{j\ell}
 (i_{j\ell}\times\operatorname{id}_{Y_{\mathbb{C}}})^*\widetilde{W}_j
 \quad\text{on }\mathcal{D}\times Y_{\mathbb{C}}
\]
is a sum of pushforwards of integral classes
\(Z_b\in\operatorname{CH}^2(b\times Y_{\mathbb{C}})\) for finitely many
irreducible fibre components \(b\) of \(f\). Indeed each irreducible
cycle in the closed complement lies in one such product. Each \(b\)
is smooth. The integer \(m_b=\lambda((Z_b)_q)\) is independent of
\(q\in b\) by algebraic equivalence. We have the numerical equality
\begin{equation}\label{equation:vertical}
 A=\sum_{j,\ell} n_{j\ell} i_{j\ell}^*L_j
       \ \equiv\ V_0=\sum_b m_b b
       \quad\text{on }\mathcal{D} .
\end{equation}
Indeed for any divisor \(T\) on \(\mathcal{D}\),
\eqref{equation:degrees} and the projection formula give
\(A\cdot T=\lambda(Z_*T)\). Representing \(T|_b\) by a divisor of
degree \(T\cdot b\) gives the contribution \((T\cdot b)m_b\).
This also covers vertical \(T\).

\smallskip
\noindent\emph{Integral representatives of the mixed maps.}
Choose \(n>0\) so that every \(nL_j\) is an integral divisor on \(Q_j\).
Over the common connected smooth open \(R^\circ\subset R\) containing
\(r_0\), normalize its line bundle along the axes given by the auxiliary
section of \(\mathcal{C}_j\) and by \(\sigma\). The resulting pointed
map from \(\mathcal{C}_j|_{R^\circ}\) to the relative Jacobian of
\(\mathcal{D}\) induces a homomorphism of relative Jacobians.
On \(r_0\) the homomorphism is \(nh_{W_j}\), hence kills \(n\)-torsion
by Corollary~\ref{corollary:integral}. Morphisms between finite
\'etale group schemes over a connected base are determined on one
geometric fibre. The homomorphism thus kills \(n\)-torsion everywhere
on \(R^\circ\) and factors through multiplication by \(n\) on the source.

On the fibre over \(r_0\) the resulting homomorphism is \(h_{W_j}\)
by surjectivity of multiplication by \(n\). The smooth proper curve
families have geometrically connected fibres. Formation of the direct
image of the structure sheaf therefore commutes with arbitrary base
change, and the sections rigidify the relative Picard functors
\cite[Tags~0E0L and 0B9N]{Stacks}. Pull back the normalized Poincar\'e bundle
using the Abel map of \(\mathcal{C}_j\) followed by the divided
homomorphism. Closing a divisor of this line bundle gives an integral
Cartier divisor \(H_j\) on the regular threefold \(Q_j\). Its mixed
map at \(r_0\) is \(h_{W_j}\). Let \(p_{\mathcal{C}_j}\) and
\(p_{\mathcal{D}}\) be the two projections from \(Q_j\). See-saw on
the generic fibre and localization give
\begin{equation}\label{equation:decomposition}
 L_j-H_j\ \sim_{\mathbb{Q}}\ p_{\mathcal{C}_j}^*U_j+
                       p_{\mathcal{D}}^*V_j+G_j ,
\end{equation}
where \(U_j,V_j\) are rational divisors on the two surfaces and \(G_j\)
is a vertical rational divisor. Here \(\sim_{\mathbb{Q}}\) denotes rational
linear equivalence. Indeed, after multiplication by \(n\) the generic
line bundle has zero mixed map, so the two factors are obtained by
restriction to the marked axes and extend by closure. Both pullbacks
in \eqref{equation:decomposition} have degree zero on every exceptional
line. Hence \(G_j\) has integral degrees on both rulings by
\eqref{equation:degrees}.

\smallskip
\noindent\emph{The two ruling degrees.}
Fix a fibre. Write \(g_{ab}\) for the coefficient in \(G_j\) of the
strict transform of the product of components \(a\) of \(\mathcal{C}_j\)
and \(b\) of \(\mathcal{D}\). Choose nodes joining \(a\) to \(a'\)
and \(b\) to \(b'\), respectively, and let \(\gamma\) be the coefficient
of the exceptional quadric over this pair. In the local model \(xy=zw=t\)
the four component planes cut the exceptional quadric in lines of
multiplicity one, opposite lines belonging to the same ruling.
The quadric occurs with multiplicity two in the fibre of \(Q_j\)
and its normal bundle has degree \(-1\) on each ruling.
By \cite[Section~3.1, pp.~33--35]{Zhang} the two degrees of \(G_j\), in some order, are
\[
 g_{ab}+g_{a'b'}-\gamma,\qquad g_{ab'}+g_{a'b}-\gamma .
\]
Their difference gives
\(g_{ab}-g_{a'b}-g_{ab'}+g_{a'b'}\in\mathbb{Z}\).
Sum these differences over the rectangles formed by paths in the two
connected dual graphs. For fixed vertices \(a_0,b_0\) we obtain
\[
 g_{ab}\equiv g_{ab_0}+g_{a_0b}-g_{a_0b_0}\pmod{\mathbb{Z}}.
\]
This also holds if either graph has just one vertex.

Let \(A'\) denote the integral line bundle class
\(\sum_{j,\ell}n_{j\ell}i_{j\ell}^*H_j\). In \(A-A'\) the terms pulled back from \(\mathcal{D}\) in
\eqref{equation:decomposition} cancel by degree zero, and the terms
from \(\mathcal{C}_j\) pull back from \(R\). For a section meeting \(a\)
the vertical part at this fibre pulls back to \(\sum_b g_{ab}b\).
Indeed the section avoids the nodes and hence the exceptional quadrics.
At the generic point of \(b\) the local equation pulls back with
multiplicity one. For fixed \(j\),
summing with weights \(n_{j\ell}\) cancels the term depending only on
\(b\) modulo \(\mathbb{Z}\). The remaining coefficients have a common
fractional part on the fibre. Since every fibre of \(\mathcal{D}\) is
reduced, subtracting this fraction times the full fibre leaves integral
coefficients. Consequently
\begin{equation}\label{equation:integralvertical}
 A-A'\ \sim_{\mathbb{Q}}\ I+f^*B
\end{equation}
for an integral vertical divisor \(I\) on \(\mathcal{D}\) and a rational
divisor \(B\) on \(R\).

\smallskip
\noindent\emph{Restriction in the integral Picard group.}
The line bundle class \(N=A'-V_0+I\) is integral.
By \eqref{equation:vertical} and \eqref{equation:integralvertical},
\(N\equiv-f^*B\). Intersecting with the section \(\sigma\) gives
\(e=N\cdot\sigma(R)=-\deg B\in\mathbb{Z}\).
For any \(r\in R\) the integral class \(N-e f^*[r]\) is numerically
trivial. It restricts trivially to \(D_{\mathbb{C}}\) by
Lemma~\ref{lemma:restriction}. Every vertical divisor restricts trivially
to this smooth connected fibre, including the fibre itself, which has
trivial normal bundle. Thus \(A'|_{D_{\mathbb{C}}}\) is trivial.
By construction this is the base change of
\(\sum_j h_{W_j}([x_j])\). Injectivity on points under extension from
\(k\) to \(\mathbb{C}\) proves the desired equality, without multiplying
the point by any integer.
\end{proof}

\section{Regularity and the main theorem}\label{section:regularity}

By \cite[Theorem~1]{ACVcurves}, every element of \(A^3(X)\) is a sum
of the type considered in Proposition~\ref{proposition:relations}.
Together with Corollary~\ref{corollary:integral} this gives a well-defined
homomorphism
\[
 \varphi_\chi\colon A^3(X)\longrightarrow J(D)(k),\qquad
 \sum_j W_{j*}x_j\longmapsto\sum_j h_{W_j}([x_j]).
\]

\begin{lemma}\label{lemma:regular}
The homomorphism \(\varphi_\chi\) is regular.
\end{lemma}

\begin{proof}
First let \(T/k\) be smooth, connected and projective, and fix
\(t_0\in T(k)\) and \(Z\in\operatorname{CH}^3(T\times X)\).
On the degree-zero group \(\operatorname{CH}_0(T)^0\) consider
\(\rho=\varphi_\chi\circ Z_*\). For every morphism \(g\colon C\rightarrow T\)
from a smooth connected projective curve, \(\rho g_*\) on \(J(C)(k)\)
is induced by the homomorphism associated with
\((g\times\operatorname{id}_X)^*Z\), by the projection formula.

Choose finitely many such curves and maps \(g_j\colon C_j\rightarrow T\) such that the sum
of their maps to the Albanese variety \(\operatorname{Alb}(T)\) is surjective,
\[
 q\colon\prod_j J(C_j)\longrightarrow\operatorname{Alb}(T).
\]
Indeed point differences generate the Albanese variety and any two
points can be joined by curves. A sum of images of maximal dimension
therefore contains every image. Let \(h\) be the sum of the corresponding
homomorphisms to \(J(D)\). For a torsion point of \(\ker q\), the sum
of the pushforwards under \(g_j\) is a torsion zero-cycle class with trivial
Albanese image. It vanishes by Roitman's torsion theorem in
characteristic zero \cite[Theorem~4.2]{Bloch}. Thus \(h\) kills all
such points.

Torsion is dense in every component of \(\ker q\). Indeed for a point
\(x\) in a component of order \(m\), choose \(w\) in the identity
component with \(mw=mx\). Translation by \(x-w\) carries its dense
torsion into the given component. The kernel is reduced in characteristic
zero, so \(h\) descends to a homomorphism from \(\operatorname{Alb}(T)\)
to \(J(D)\). Appending any further curve gives the same descended map
by surjectivity of \(q\). On point differences the required morphism
is consequently the composite with the Albanese map based at \(t_0\).

For a general smooth connected \(T\), take a smooth projective
compactification of each affine open by resolution of singularities.
Localization extends the restricted cycle to the compactification
times \(X\). Apply the projective case based at a point of the open,
then translate by the constant correcting the base point to \(t_0\).
The morphisms agree on overlaps since they agree on closed points
and the source is reduced. Hence they glue.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem:extension}]
Take \(C=D\) and \(W=\Delta_D\times z\) for any
\(z\in\operatorname{CH}^2(Y_k)\). The right side of
\eqref{equation:numerical} is \(\lambda(z_{\mathbb{C}})(\Delta_D\cdot a)\).
Thus \(h_W=\lambda(z_{\mathbb{C}})\operatorname{id}_{J(D)}\).
The definition of \(\varphi_\chi\) gives the formula, and
Lemma~\ref{lemma:regular} gives regularity.

For every \(W\), the right side of \eqref{equation:numerical} is additive
in \(\chi\) and determines \(L_W\) uniquely. Passage to the mixed
homomorphism \(h_W\) preserves addition, first over \(\mathbb{Q}\) and
then integrally by Corollary~\ref{corollary:integral}, since the group
of homomorphisms between abelian varieties is torsion-free. The formula
defining \(\varphi_\chi\) is additive in these homomorphisms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem:main}]
Choose \(F,Y,z_j\) as in Theorem~\ref{theorem:characters} and let
\(\chi_i\colon\Gamma_Y\rightarrow\mathbb{Z}\) be the \(i\)-th coordinate
with respect to the basis \(\{\nu((z_j)_{\mathbb{C}})\}_{j\geq1}\). Choose a single \(d\) generic over \(F\),
which is possible by countability. Then \(k\) is countable. Use
\(Y_k\) and the base changes of the \(z_j\) in the main theorem.
The maps \(\varphi_i=\varphi_{\chi_i}\) given by
Theorem~\ref{theorem:extension} satisfy \eqref{equation:splitting}
over \(k\).

The extension \(\mathbb{C}/k\) is separable. Regular homomorphisms
base change compatibly with families by \cite[Section~1.4, Lemma~2.2,
Corollary~2.3 and the beginning of Section~3]{ACVregular}.
The direct limit construction there preserves addition. Thus the
base changes of the \(\varphi_\chi\) still depend additively on
\(\chi\). Let \(e_j=\nu((z_j)_{\mathbb{C}})\). On \(J(D)\times D\)
take the Poincar\'e bundle normalized at a \(k\)-point of \(D\) and
form the exterior product of its first Chern class with \(z_j\).
Applying \(\varphi_\chi\) to this family gives a morphism on \(J(D)\)
equal to multiplication by \(\chi(e_j)\) on \(k\)-points, hence as a
morphism. The same equality holds on all complex points after base
change. Taking \(\chi=\chi_i\) proves the theorem.
\end{proof}

\section{Integral Lawson homology}\label{section:lawson}

We work over \(\mathbb{C}\) in the notation of
Theorem~\ref{theorem:lawson} and write \(\varphi_\chi\) for the
base change of the regular homomorphism of Theorem~\ref{theorem:extension}.

\begin{proof}[Proof of Theorem~\ref{theorem:lawson}]
For \(e_j=\nu(z_j)\) and \(\xi\in J(D)(\mathbb{C})\) the proof of
Theorem~\ref{theorem:main} gives
\[
 \varphi_\chi(\xi\times z_j)=\chi(e_j)\xi .
\]

Choose \(d_0\in D(\mathbb{C})\) and cycle representatives \(Z_j\) of
\(z_j\). The algebraic families of differences
\[
 f_j\colon D(\mathbb{C})\longrightarrow G_1(X),\qquad
 d\longmapsto ([d]-[d_0])\times Z_j
\]
are continuous based maps by continuity of exterior product
\cite[proof of Proposition~5.3]{Hu}. Two algebraically equivalent
representatives are joined by a path in \(Z_1(Y)\) by
\cite[Lemma~2.1]{Hu}. Taking exterior products along this path
gives a based homotopy of the corresponding maps \(f_j\).
Since the fundamental group of a topological group is abelian,
the maps \(f_j\) induce homomorphisms
\(u_j\colon H\rightarrow L_1H_3(X)\). Under the Dold--Thom
identification these are the exterior products in the statement.
Indeed for an irreducible curve in \(Z_j\) with normalization
\(C\rightarrow Y\), the corresponding map on cycles is flat pullback
to \(D\times C\) followed by projective pushforward to \(D\times Y\).
Taking the sum with the coefficients of \(Z_j\) gives the indicated
map on loops. Naturality of the cycle map for these operations
\cite[Proposition~2.5 and (2.6)]{Walker} gives
\[
 \Phi_{1,3}u_j(a)=a\times\operatorname{cl}(z_j)=0
 \qquad(a\in H),
\]
where \(\operatorname{cl}(z_j)\in H_2(Y,\mathbb{Z})\) is the homology
class. Thus the sum of the \(u_j\) defines \(U\).

By \cite[Lemma~6.1]{Hu}, the composition of the map to Chow classes
with \(\varphi_\chi\) descends to a continuous homomorphism
\(Q_1(X)\rightarrow J(D)(\mathbb{C})\). Identify \(H_1(J(D),\mathbb{Z})\)
with \(H\) by the Abel map based at \(d_0\). The induced map
\(p_\chi\colon\Lambda_1(X)\rightarrow H\) is additive in \(\chi\)
by Theorem~\ref{theorem:extension} and its compatibility with base
change. Indeed, pointwise addition of maps to a topological abelian
group induces addition on fundamental groups. The composite of \(f_j\)
with the map to \(J(D)(\mathbb{C})\) is the Abel map multiplied by \(\chi(e_j)\),
so
\begin{equation}\label{equation:loop}
 p_\chi\kappa_1u_j=\chi(e_j)\operatorname{id}_H .
\end{equation}

To obtain a single retraction for the countable direct sum we must
check finite support. For \(b\in\Lambda_1(X)\), consider the homomorphism
\[
 \operatorname{Hom}(\Gamma_Y,\mathbb{Z})
     =\prod_{j\geq 1}\mathbb{Z}\longrightarrow H,\qquad
 \chi\longmapsto p_\chi(b),
\]
where the identification uses the basis \((e_j)_{j\geq 1}\).
By Specker's theorem \cite{Specker}, in the form stated in
\cite[Section~2, p.~118]{Blass}, each of its six integer coordinates
factors through a finite subproduct. Taking the union of these six
finite sets of indices shows that \(p_{\chi_i}(b)=0\) for
all but finitely many coordinate characters \(\chi_i\). Consequently
\(r(b)=(p_{\chi_i}(b))_{i\geq 1}\) belongs to the direct sum.
Equation~\eqref{equation:loop} gives \(r\kappa_1 U=\operatorname{id}\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corollary:density}]
Corollary~\ref{corollary:obstruction} gives \(\beta_W f_j=0\) for
every \(j\). Thus \(\kappa_1 U\) takes values in \(\ker\rho_W\),
and the restriction of \(r\) is a retraction.
By \cite[Theorem~1.1(iii)]{Hu}, \(\Lambda_1(X)\) is a free
abelian group with at most countable rank. Its subgroup \(K_1^{\mathrm{per}}(X)\) is free,
and both groups have countably infinite rank. The map on \(Q_1(X)\)
induced by \(\beta_W\) has nontrivial kernel, since the composite of
\(f_j\) with the quotient to \(Q_1(X)\) induces an injection on
\(H_1(D,\mathbb{Z})\) and maps into this kernel. This proves failure
of Walker density. The value of \(s_2(X)\) follows from
\cite[Theorem~1.6]{ChenHu} in dimension four.
\end{proof}

The comparison in \cite[Theorem~8.2, (8.6)]{Hu} identifies
\(K_1^{\mathrm{per}}(X)\) with the quotient of
\(L_1H_3(X)_{\mathrm{hom}}\) by the image of
\(\pi_1(\overline{R_1(X)},0)\). Here \(H_3(X,\mathbb{Z})\) is
torsion-free by the K\"unneth formula. Our argument does not determine
the rank of \(\pi_1(\overline{R_1(X)},0)\).

\emph{AI disclosure.}
OpenAI's GPT 6.3 models in Codex were used in developing and
checking the mathematical arguments. They were also
used to search for and compare references and to  revise the text.
 The authors are responsible for the statements,
proofs and references.

\end{document}